\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\rc}{\rho_{\mathrm c}}
\newcommand{\emp}{\varnothing}
\DeclareMathOperator{\tr}{tr}

\title{Stationary vacancies and the critical density\\
of activated random walk at high sleep rates}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study stationary activated random walk on cubes of side $n$ with
killing on exit. At sleep rate $\lambda$ put
$\mu=\pi/(\lambda\log\lambda)$ in dimension two and
$\mu=1/(\lambda g(0))$ in higher dimensions, where $g(0)$ is the
simple random walk Green function at the origin. For each fixed
$\epsilon\in(0,1)$ the probability that the vacancy count differs from
$\mu n^d$ by at least $\epsilon\mu n^d$ is at most
$2\exp(-c_\epsilon\mu n^d)$ for all sufficiently large $\lambda$ and
then all sufficiently large $n$. We compare the laws of the configuration
outside a marked site before and after a return. A determinant formula
for full occupancy then gives exponential moment bounds of both signs.
We deduce $1-\rho_{\mathrm c}\sim\mu$ for the critical density on the
lattice, obtaining the planar constant $\pi$ and recovering the known
transient asymptotic.
\end{abstract}



\section{Introduction}

In activated random walk on $\Z^d$, each active particle jumps at
rate one to a uniform nearest neighbor and sleeps at rate $\lambda$
when alone. An arrival immediately wakes a sleeper. At high sleep
rates a lone particle seldom jumps before falling asleep. When it
does jump, the vacancy it leaves may be filled on a return. In the
plane the walk is recurrent, and the leading vacancy density depends
on how long returns remain effective. We show that the relevant
Green function discounts visits on the scale of $\lambda$ steps.

\begin{definition}[Stationary vacancies]
On finite nonempty $V\subset\Z^d$ kill exits. Add an active particle
at an independent uniform site and stabilize until all activity
ceases. Iterate this operation on stable configurations, identified
with their occupied sets. Under the unique stationary law $\pi_V$,
write $H$ for the vacancy set and $K_V=|H|$.
\end{definition}

\begin{definition}[Critical density]\label{def:infinite}
On $\Z^d$ start independent Bernoulli occupations of density $\rho$,
all active. Fixation means finitely many visits at each site. Put
$\rc=\sup\{\rho\in[0,1]:\Pp_\rho(\text{fixation})=1\}$.
\end{definition}

For discrete simple random walk $Y$ let
$g_w=\sum_{k\ge0}w^k\Pp_0(Y_k=0)$, with the subscript denoting
the starting point, and put $g(0)=g_1$ in transient dimensions.
For $\lambda>1$ set
\begin{equation}
 t=\lambda^{-1},\qquad p=\frac{1}{1+t},\qquad z=1-p,\qquad
 h=\begin{cases}
  \pi^{-1}\log\lambda,&d=2,\\
  g(0),&d\ge3,
 \end{cases}
 \qquad \mu=\frac{t}{h}.
\end{equation}
Logarithms are natural.

\begin{theorem}\label{thm:main}
Fix $d\ge2$ and let $B_n=\{1,\ldots,n\}^d$. For every
$\epsilon\in(0,1)$ there are $c_\epsilon>0$ and
$\lambda_0=\lambda_0(d,\epsilon)$ such that for every
$\lambda\ge\lambda_0$ and all $n\ge n_0(d,\lambda,\epsilon)$,
\begin{equation}\label{eq:tails}
 \Pp\left(\left|\frac{K_{B_n}}{\mu n^d}-1\right|\ge\epsilon\right)
 \le 2\exp(-c_\epsilon\mu n^d).
\end{equation}
Moreover, as $\lambda\to\infty$,
\begin{equation}\label{eq:threshold}
 1-\rc(d,\lambda)\sim\mu
 =\begin{cases}
 \displaystyle\frac{\pi}{\lambda\log\lambda},&d=2,\\[5pt]
 \displaystyle\frac{1}{\lambda g(0)},&d\ge3.
 \end{cases}
\end{equation}
\end{theorem}

\subsection{Background and proof strategy}

The connection between the two densities is discussed in \cite{LS}.
Asselah, Forien and Gaudilli\`ere \cite{AFG} proved $\rc<1$, with a
planar lower bound on $1-\rc$ of order $1/(\lambda\log^2\lambda)$.
Kaufman and Meisel \cite[Theorem~2]{KM} proved \eqref{eq:threshold}
for $d\ge3$ and the planar bound $1-\rc=O(\mu)$. Their equation~(14)
already implies the sharp planar upper bound
$\limsup(1-\rc)/\mu\le1$ (Remark~\ref{rem:km}). The matching lower
bound here comes from the lower tail of $K_{B_n}$.

Shmalo \cite[Theorem~1.3(a)]{Sdet} bounds a lower vacancy tail with
a rate-dependent window. His cube theorem \cite[Theorem~1]{Scube}
identifies the limiting occupied fraction at fixed rate with the
critical density defined using Poisson input. This agrees with
Definition~\ref{def:infinite} by initial-law universality
\cite[Theorem~2.13]{R}, since both product laws are ergodic and the
threshold is at most one. See also the conditional concentration
result \cite[Theorem~1]{Sshape}. A fixed-rate exponential bound
at absolute tolerance $\epsilon\mu$ still requires control of its
exponent as $\lambda$ grows.

For fixed $V$ the expansion in \cite[Lemma~4.2]{negative} gives
$\Pp(x\in H)=t/G_{xx}+O_V(t^2)$ for the killed Green matrix $G$.
The negative association theorem there also has a graph-dependent
rate cutoff \cite[Theorem~4.1]{negative}. Here $n$ grows at fixed
$\lambda$. In the plane $G_{xx}$ diverges in the bulk.
Lemma~\ref{lem:return} compares the return law at each outside
configuration. This bounds conditional vacancy odds by a discounted
Green function. A determinant estimate for full occupancy supplies
the normalization needed for the lower tail.

\section{Stabilization and full occupancy}

Let $N=|V|$, let $P$ be the walk matrix restricted to $V$, and put
$P_{i\partial}=1-\sum_jP_{ij}$. At each site use an independent
stack of independent instructions, sleep with probability $p$ and
each jump direction with probability $z/(2d)$. These are the marks
of rate $1+\lambda$ clocks per active particle, including failed
sleeps. A legal toppling reads the next instruction at an active
site. Sleep affects only a singleton. A jump moves one unit, killing
it on exit.

On a \emph{reserved} set $F\subseteq V$ require at least two particles
to topple, as in weak stabilization \cite{ST,KM}. A lone active
particle waits and counts as occupied. At crowded sites one may read
through sleeps to the next jump, whose direction is uniform. Given
any finite stopped history based on revealed data, unread stacks
retain their independent laws by conditioning on each history.
Any such rule continued until stable terminates almost surely.
Indeed, for initial mass $m>0$ put
$b=m\max_{x\in V}\operatorname{dist}(x,V^c)$ in graph distance.
Prescribing jumps decreasing the sum of distances until stable gives
conditional probability at least $(z/(2d))^b$ of finishing in each
block of $b$ topplings.

\begin{lemma}[Least action]\label{lem:least}
A legal history uses at most the sitewise instruction counts of any
stabilization with the same data. The stabilizing system may also
have extra active particles, a larger domain with unchanged reservations
on $V$, or some sleeps replaced by null instructions.
\end{lemma}

\begin{proof}
Order states as $0,\mathfrak s,1,2,\ldots$ for empty, sleeping and
positive active counts. Moving arrivals before legal local operations
preserves legality and output. In either order a singleton sleep and
an arrival give two actives, and a jump subtracts one unit. Operations
are increasing on their legal domains and nullifying sleep weakly
increases the output.

At a first attempted excess over the stabilizing counts, the local
prefix at that site has the same length as in the stabilization.
Incoming jumps are no more numerous since the other prefixes are
shorter or equal and jump positions agree. Moving arrivals first
bounds the local state by its stable comparison state, a contradiction.
\end{proof}

Thus stabilizations agree in counts (the odometer) and states.
Delayed additions may be moved to the start by the same commutations.
One may also impose extra reservations on initially active sites,
stabilize, release them and continue. All earlier moves remain legal
and each released site retains one active particle.

\subsection{Addition operators}

On stable supports let $a_i$ add at $i$ and stabilize, acting on row
measures. A waiting resident behaves like a sleeper on arrival.
The operators commute by delayed addition and fresh stacks. With
$\delta_S$ unit mass at $S$, write
\[
 J_i=P_{i\partial}I+\sum_jP_{ij}a_j,\qquad
 U_i=a_i-J_i,\qquad \pi^F=\delta_\emp\prod_{i\in V}a_i .
\]

\begin{lemma}[Filled input]\label{lem:sampler}
The law $\pi^F$ from one active per site is invariant under every
$a_i$ and is the unique stationary law for uniform additions. In particular
$\pi^\emp=\pi_V$ as in \cite[Theorem~1 and Lemma~6]{LL}.
\end{lemma}

\begin{proof}
Two additions at $i$ permit an immediate excess jump leaving the
same local state as one addition. Thus $a_i^2=a_iJ_i$, so
$a_iU_i=0$ and $\pi^F U_i=0$. Hence $v_i=\pi^F a_i-\pi^F$ satisfies
$v_i=\sum_jP_{ij}v_j$. Some power of $P$ has maximum row sum below
one by finite paths to exit, so $v=0$.

Put $p_i=1$ on $F$, $p_i=p$ elsewhere and $t_i=(1-p_i)/p_i$.
For $i\notin S$ the first decision gives
$\delta_S a_i=p_i\delta_{S\cup\{i\}}+(1-p_i)\delta_S J_i$.
Solving and inserting sites successively yields
\begin{equation}\label{eq:insert}
 \delta_S=\delta_\emp\prod_{i\in S}(a_i+t_iU_i).
\end{equation}
All factors preserve $\pi^F$. Commuting them past the filled additions
gives $\delta_S\prod_{i\in V}a_i=\pi^F$. A prescribed permutation
occurs with probability $N^{-N}$ per independent block of $N$ inputs.
After that block the law stays $\pi^F$ for any driving sequence.
\end{proof}

\subsection{Full occupancy}

Let $L=I-P$, $G=L^{-1}$, both positive definite by symmetry and
escape. Write $M[D]$ for a principal submatrix, with empty determinant
one. The following identity specializes \cite[Theorem~2.3]{negative}.
See also \cite[Proposition~5.4]{collection} and \cite[Section~3]{Sline}.

\begin{proposition}\label{prop:atom}
With $G$ computed on all of $V$,
\begin{equation}\label{eq:atom}
 \frac1{\pi^F(V)}=Z_F:=\sum_{D\subseteq V\setminus F}
                   \frac{t^{|D|}}{\det G[D]} .
\end{equation}
\end{proposition}

\begin{proof}
Set $c_D=(\delta_\emp\prod_{j\in D}U_j\prod_{j\notin D}a_j)(V)$.
For $i\in D$ omit $U_i$ from this row, calling the result $w$.
Then $w(V)=0$ since each term adds at most $N-1$ particles. Put
$v_j=(wa_j)(V)$ and $B=V\setminus D$. Thus $(wU_j)(V)=(Lv)_j$.
By $a_jU_j=0$, $v$ vanishes on $D\setminus\{i\}$ and $Lv$ on $B$.
Eliminating $v_B$ gives
\[
 c_D=(Lv)_i=(L_{ii}-L_{iB}L[B]^{-1}L_{Bi})v_i
 =\frac{\det L[B\cup\{i\}]}{\det L[B]}c_{D\setminus\{i\}} .
\]
The correction is zero for empty $B$. The ratios telescope to
$\det L/\det L[B]=1/\det G[D]$ since the inverse Schur complement
is $G[D]$. Thus $c_D=c_\emp/\det G[D]$. Taking the full coordinate
in \eqref{eq:insert} with $S=V$ gives
$1=\sum_D c_D\prod_{i\in D}t_i=c_\emp Z_F$, with $c_\emp=\pi^F(V)$.
\end{proof}

\section{Returns to a marked site}

Fix $x\in A\subseteq V$, $x\notin F$. Require at least one active
particle initially at each site of $A\cup F$, allowing arbitrary
states elsewhere, including sleepers. Let $\tau$ be the first positive
return to $x$ and $\sigma_A$ the first exit from $A$ for $Y$ started
at $x$. Define
\begin{align*}
 R_A(x)&=[(I-pP[A])^{-1}]_{xx},&
 r_A(x)&=\E_x[p^{\tau-1}\ind_{\{\tau<\sigma_A\}}],\\
 b_A(x)&=t(1-r_A(x)),&
 q_A(x)&=\frac{b_A(x)}{1+b_A(x)} .
\end{align*}
The integrand is zero off the return event. Splitting the discounted
visit series at $\tau$ gives $R_A(x)=1+pr_A(x)R_A(x)$, hence
\begin{equation}\label{eq:bgreen}
 b_A(x)=\frac{t}{p}\bigl(R_A(x)^{-1}-z\bigr).
\end{equation}

\subsection{The returning trajectories}

Reserve $x$ as well and stabilize. Write $\nu$ for the law of the
support outside $x$, which itself stays occupied. From any such
pattern send the resident of $x$ one uniform step, leaving $x$ empty.
Stabilize with $F\cup\{x\}$ reserved. Denote the substochastic kernels
on outside patterns by $K_1,K_0$ according as $x$ receives a return
or none. Once refilled it stays occupied. Inequalities of measures
below hold at every individual pattern.

\begin{lemma}[Return comparison]\label{lem:return}
One has $\nu K_1\ge r_A(x)\nu$.
\end{lemma}

\begin{proof}
Use a common rule for all trajectories. Immediately forward the
excess through occupied sites other than $x$, postponing singleton
trials. Stop this path at $x$, a vacancy or exit. Then complete in
fixed legal order, counting any later return too.

For a first-return path $\gamma$ in $A$ of length $\ell$ let
$T_\gamma$ be the subkernel for following exactly this path through
occupied intermediate sites and then completing. The path events
are disjoint, so $\sum_\gamma T_\gamma\le K_1$.

Let $S$ consist of the distinct intermediate vertices outside $F$.
Repeat the initial stabilization with $S$ additionally reserved,
obtaining outside law $\nu_S$. Releasing $S$ with $x$ still reserved
and completing gives $\nu$. Immediate sleeps throughout $S$ preserve
the pattern, so $\nu\ge p^{|S|}\nu_S$.

Now apply $T_\gamma$ to patterns from $\nu_S$, treating ordinary
occupants, including those in $S$, as sleepers. Every intermediate
site is occupied. Each required direction costs a factor $1/(2d)$.
Each intermediate departure leaves one active resident, who waits
if the site lies in $F$. A repeated visit raises the count to two and leaves one
active on departure. At return the entire state therefore agrees
with that obtained by releasing $S$ before any singleton trials.
The continuation uses fresh instructions. Thus
\[
 \nu_S T_\gamma=(2d)^{-\ell}\nu,\qquad
 \nu T_\gamma\ge p^{|S|}(2d)^{-\ell}\nu
               \ge p^{\ell-1}(2d)^{-\ell}\nu .
\]
Although $\nu_S$ depends on $\gamma$, the left side of the inequality
uses the same $\nu$ for all paths. Summing the last coefficients
gives $r_A(x)$ by first return.
\end{proof}

\subsection{Release and conditional vacancy odds}

With only $F$ reserved let $\alpha,\beta$ be the outside measures
restricted to final occupancy and vacancy at $x$, respectively. For the deletion
identity in the filled case see \cite[Proposition~7.5]{collection}.

\begin{proposition}\label{prop:local}
For the stated input on $A\cup F$,
$\alpha\ge(1-q_A(x))\nu$. In particular the probability of a final
vacancy at $x$ is at most $q_A(x)$.
\end{proposition}

\begin{proof}
Release $x$ from $\nu$. Sleep finishes the process. A jump runs the
experiment defining $K_0,K_1$, and after return and completion we
release $x$ again. The probability of $k$ successive returning jumps
is at most $z^k$, so
\begin{equation}\label{eq:release}
 \alpha=p\sum_{k\ge0}z^k\nu K_1^k=p\nu+z\alpha K_1,\qquad
 \beta=(z/p)\alpha K_0=t\alpha K_0 .
\end{equation}
By positivity and Lemma~\ref{lem:return},
$\nu K_1^k\ge r_A(x)^k\nu$. Hence
$\alpha\ge p\nu/(1-zr_A(x))=(1-q_A(x))\nu$.
Take masses to conclude.
\end{proof}

Now take one active everywhere and $A=V$, writing $b_x,q_x,R_x$
for the corresponding quantities.

\begin{proposition}\label{prop:odds}
For filled input $\beta\le q_x\nu\le b_x\alpha$. Consequently under
$\pi_V$,
\begin{equation}\label{eq:pattern}
 \Pp(H=D)\le Z_\emp^{-1}\prod_{x\in D}b_x\qquad(D\subseteq V).
\end{equation}
\end{proposition}

\begin{proof}
On outside patterns let $J$ add at the occupied reserve $x$ and
stabilize with $F\cup\{x\}$ reserved. Since $\nu$ is the outside
marginal of $\pi^{F\cup\{x\}}$, Lemma~\ref{lem:sampler} gives
$\nu J=\nu$. Moreover,
\[
                         J=K_0+K_1J .
\]
Indeed, after the first excess jump postpone delivery of the remaining
unit at $x$ until the experiment with $x$ empty has stabilized.
Moving that addition back to the start preserves legality and output.
Without a return its delivery simply fills $x$. With any returns it
adds one to the occupied reserve.

By \eqref{eq:release},
\[
 \alpha J+\beta=\alpha J+\frac zp\alpha(J-K_1J)
 =\frac1p\alpha(I-zK_1)J=\nu J=\nu .
\]
Proposition~\ref{prop:local} gives $\alpha J\ge(1-q_x)\nu$, hence
$\beta\le q_x\nu\le b_x\alpha$. Taking $F=\emp$ with the outside
pattern fixed gives $\Pp(H=D)\le b_x\Pp(H=D\setminus\{x\})$
for $x\in D$. Iteration ends at $\Pp(H=\emp)=Z_\emp^{-1}$ by \eqref{eq:atom}.
\end{proof}

\section{Exponential moments and stationary tails}

Write $Z=Z_\emp$ and $K=K_V$. Retaining $Z^{-1}$ in
\eqref{eq:pattern} is essential for negative $u$.

\begin{lemma}\label{lem:mgf}
For every $u\in\mathbb R$ and $a>0$,
\begin{align}
 \frac1N\log\E e^{uK}
 &\le \frac1N\sum_{x\in V}\log(1+e^u b_x)-\frac1N\log Z
 \notag\\
 &\le \frac1N\log\det(I+aG)-2\log(1+\sqrt{at})
        +\frac{e^u t}{pN}\sum_{x\in V}R_x^{-1}.
 \label{eq:mgf}
\end{align}
\end{lemma}

\begin{proof}
Sum \eqref{eq:pattern} with the positive weights $e^{u|D|}$ to get
the first inequality. By Cauchy--Schwarz,
\begin{align*}
 (1+\sqrt{at})^{2N}
 &=\left(\sum_{D\subseteq V}
       \sqrt{\frac{t^{|D|}}{\det G[D]}}\,
       \sqrt{a^{|D|}\det G[D]}\right)^2\\
 &\le Z\sum_{D\subseteq V} a^{|D|}\det G[D]
   = Z\det(I+aG).
\end{align*}
The last equality follows by multilinearity in the columns.
Now use $\log(1+e^u b_x)\le e^u b_x$ and \eqref{eq:bgreen}.
\end{proof}

\subsection{Green functions in large cubes}

For $s>0$ let
\[
 f(s)=\frac{g_{1/(1+s)}}{1+s},\qquad
 \phi(\theta)=\frac1d\sum_{j=1}^d\cos\theta_j .
\]
Integrating $\phi^k$ against normalized Lebesgue measure on the
torus selects exactly the walks returning at time $k$. Summing the
geometric series gives
\[
 f(s)=\int_{[-\pi,\pi]^d}
        \frac{1}{1+s-\phi(\theta)}\,\frac{d\theta}{(2\pi)^d}.
\]
Only the origin is singular at $s=0$, with
$1-\phi(\theta)=|\theta|^2/(2d)+O(|\theta|^4)$. For $d\ge3$ the
singularity is integrable, giving $f(0+)=g(0)<\infty$.
For $d=2$, replace $1-\phi(\theta)$ by $|\theta|^2/4$ on a small
disk of fixed radius $\delta$. The error in the integrand is bounded
by $C|\theta|^4/(s+|\theta|^2)^2$, uniformly integrable there.
Polar integration gives
\[
 \frac1{2\pi}\int_0^\delta\frac{r\,dr}{s+r^2/4}
        =\frac1\pi\log\left(1+\frac{\delta^2}{4s}\right).
\]
The remaining integral is bounded. In particular,
\begin{equation}\label{eq:greenasy}
 \begin{aligned}
 f(s)&=\pi^{-1}\log(1/s)+O(1) &&(d=2,\ s\downarrow0),\\
 g_p&=(1+t)f(t)\sim h &&(d\ge2,\ t\downarrow0).
 \end{aligned}
\end{equation}

Take $V=B_n$ and $N=n^d$. For each fixed $p<1$,
\begin{equation}\label{eq:bulk}
       \lim_{n\to\infty}\frac1N\sum_{x\in B_n}R_x^{-1}=g_p^{-1}.
\end{equation}
Indeed, for sites at graph distance greater than $j$ from the
complement, the series for $R_x$ and $g_p$ agree through step $j$.
Their difference is at most $p^{j+1}/(1-p)$, and both are at least
one. The remaining sites have vanishing proportion as $n\to\infty$
at fixed $j$. Then let $j\to\infty$.

For the determinant, write $\det(I+aG)=\det(L+aI)/\det L$ and
differentiate the logarithm. Bounding killed return probabilities
by unrestricted ones in the resolvent series gives
\begin{equation}\label{eq:trace}
 \frac1N\log\det(I+aG)
  =\int_0^a\frac1N\tr\bigl(((1+s)I-P)^{-1}\bigr)\,ds
  \le\int_0^a f(s)\,ds .
\end{equation}
For each $s>0$ the normalized trace tends to $f(s)$ by the same
boundary strip argument with discount $(1+s)^{-1}$. Since $f$ is
integrable at zero even in the plane, dominated convergence gives
equality in the limit for fixed $a$.

\subsection{Balancing the two Green function estimates}

Choose $a=t/h^2$ so that $ah=\sqrt{at}=\mu$. In dimension two,
$\log(1/a)=\log\lambda+2\log h\sim\log\lambda$ and
$\int_0^a\log(1/s)\,ds=a(1+\log(1/a))$. Thus \eqref{eq:greenasy}
and the transient limit of $f$ give, in every dimension under
consideration,
\begin{equation}\label{eq:balance}
 \int_0^a f(s)\,ds\sim\mu,\qquad
 2\log(1+\sqrt{at})\sim2\mu,\qquad
 \frac{t}{pg_p}\sim\mu .
\end{equation}
Combining Lemma~\ref{lem:mgf} with \eqref{eq:bulk}--\eqref{eq:balance}
shows that for each fixed $u\in\mathbb R$,
\begin{equation}\label{eq:limitmgf}
 \limsup_{n\to\infty}
 \frac{\log\E e^{uK_{B_n}}}{\mu n^d}
 \le e^u-1+o_{\lambda\to\infty}(1).
\end{equation}

\begin{proof}[Proof of \eqref{eq:tails}]
Let $I(s)=s\log s-s+1$ for $s>0$ and choose
\[
 c_\epsilon=\tfrac14\min\{I(1-\epsilon),I(1+\epsilon)\}>0 .
\]
The strict inequality follows from strict convexity and $I'(1)=I(1)=0$.
Apply \eqref{eq:limitmgf} at $u=\log s$ for $s=1-\epsilon$ and
$s=1+\epsilon$. Choose $\lambda_0$ so that both error terms are at
most $c_\epsilon$ for $\lambda\ge\lambda_0$. At each such rate choose
$n_0$ so that both normalized logarithmic moments are at most
$e^u-1+2c_\epsilon$ for $n\ge n_0$.
On $\{K_{B_n}\le s\mu N\}$ for $s<1$, or
$\{K_{B_n}\ge s\mu N\}$ for $s>1$, one has
$e^{uK_{B_n}}\ge e^{us\mu N}$. Markov's inequality bounds the
respective probability by
\[
 \exp\bigl(-(I(s)-2c_\epsilon)\mu N\bigr)
 \le \exp(-c_\epsilon\mu N).
\]
Adding proves \eqref{eq:tails}.
\end{proof}

\section{The Bernoulli fixation threshold}

\begin{proof}[Proof of \eqref{eq:threshold}]
Let $S_n(\rho)$ count particles retained in $B_n$ from independent
Bernoulli input. If fixation holds almost surely, then
\[
 \frac{\E S_n(\rho)}{n^d}\longrightarrow\rho
 \quad\text{along odd }n .
\]
Indeed $\rho n^d-\E S_n(\rho)$ is the expected number of exits.
By the exit criterion \cite[Theorem~2.11]{R} (see also
\cite[Proposition~3]{RT}), a positive limsup of expected exits
per site implies activity. The criterion applies to this
i.i.d.\ input after centering odd cubes at zero.

We claim $\E S_n(\rho)\le n^d-\E K_{B_n}$. Condition on the initially
occupied set $W$ and start two systems full on identical stacks, as
in the thinning argument of \cite[Lemma~7]{Forien}. Stabilize the
first ordinarily. In the second, route each label from $B_n\setminus W$
in turn to the exterior, holding all others still and consuming every
sleep encountered as a null instruction. Fresh uniform directions
ensure exit almost surely. Only the particles of $W$ remain, active at
their original sites. Stabilization on fresh unread stacks gives the
thinned law. For each realization fix the altered sleep positions.
Lemma~\ref{lem:least} shows that the second system, including routing,
uses every exit instruction of the first. Since both started full,
the first retains at least as much. Now apply Lemma~\ref{lem:sampler}.

At each sufficiently large fixed rate, \eqref{eq:tails} implies
$\liminf_n\E K_{B_n}/n^d\ge(1-\epsilon)\mu$. Thus every fixating
density satisfies $\rho\le1-(1-\epsilon)\mu$. Taking the supremum gives
\[
                   1-\rc\ge(1-\epsilon)\mu .
\]

Conversely, fix finite $A\ni0$ and $\rho>\rc$ with $\rho\le1$.
This ergodic input stays active almost surely
\cite[Theorems~2.7 and 2.13]{R}. Use the filling argument of \cite[Lemmas~9--10]{JKM}
and \cite[Proposition~3]{KM}. For $\delta>0$ take $R$ so large
that stabilizing in $Q_R=[-R,R]^d\cap\Z^d\supset A$ with $A$
reserved leaves one active at every site of $A$ with probability
at least $1-\delta$. Indeed, if $y\in A$ is left empty then it
has never toppled. Immediate sleeps at all waiting sites, of conditional
probability at least $p^{|A|}$, then give ordinary stabilization
with zero topplings at $y$. The probability of zero topplings tends
to zero by the odometer criterion \cite[Theorem~2.7]{R}. Sum over $A$.

For each $x+Q_R\subseteq B_n$ first perform this translated
stabilization, postponing all moves outside the small cube.
Keep particles leaving it at their arrival sites unless they exit
$B_n$. Interior moves are unchanged. Release the reservations and complete.
On success fresh stacks and Proposition~\ref{prop:local} give conditional
occupancy probability at least $1-q_A(0)$ at $x$, even with sleepers
elsewhere. Order independence permits a different rule for each $x$.
Thus for $n>2R$,
\[
 \rho n^d\ge\E S_n(\rho)\ge(n-2R)^d(1-\delta)(1-q_A(0)).
\]
Let $n\to\infty$, then $\delta\downarrow0$ and $\rho\downarrow\rc$.
This yields $\rc\ge1-q_A(0)$, automatic if $\rc=1$.
Let $A\uparrow\Z^d$ at fixed rate. Since $R_A(0)\uparrow g_p$, \eqref{eq:bgreen} gives
\[
 1-\rc\le\frac{b_\infty}{1+b_\infty},\qquad
 b_\infty=\frac tp(g_p^{-1}-z)\sim\mu
\]
by \eqref{eq:greenasy} and $zh\to0$. Letting $\epsilon\downarrow0$
in the lower bound after taking the high-rate limit proves Theorem~\ref{thm:main},
without assuming fixation at criticality.
\end{proof}

\begin{remark}\label{rem:km}
In the plane \cite[equation~(14)]{KM} gives
$1-\rc\le t/G_{D_r}(0,0)+t^2|D_r|$ for a centered ball $D_r$,
by renewal at zero. Take $r=\lfloor\sqrt{\lambda}/\log\lambda\rfloor$,
$s=(\log r)/r^2$, $w=(1+s)^{-1}$. For the exit time $\sigma$,
stopping $|Y_k|^2-k$ at $k\wedge\sigma$ gives
$\Pp_0(\sigma\le k)\le Ck/r^2$. Summing against $(1-w)w^k$ yields
$\E_0 w^\sigma\le C/(sr^2)=o(1)$. By first hitting zero after exit,
lost discounted visits have expectation at most $g_w\E_0 w^\sigma$.
Thus $G_{D_r}(0,0)\ge(1-o(1))g_w$, where
$g_w\sim(2/\pi)\log r\sim h$. Since $t^2|D_r|=o(\mu)$ this already
gives the planar upper bound on the deficit to first order.
\end{remark}

\bibliographystyle{plain}
\bibliography{refs}
\end{document}